\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{17 December 2026}
\title[Six-axis suffix]{A six-axis suffix in a weighted comparison of three-forms}
\begin{document}
\begin{abstract}
A paired link forces an inequality on the weights at a hypothetical
violating maximum. We use this inequality at a different cut in the
array. Two determinants on six axes then suffice. We give a coefficient
test at the larger root of a quadratic and apply it to one of the ten
direct comparisons remaining after Paper 153.
\end{abstract}
\maketitle
\section{A weighted word}
Number eight orthogonal axes from zero. Put $p_i=\sqrt{w_i}e_i$ for
positive weights $w_i$ and unit coordinate covectors $e_i$. Identify
vectors with covectors by the inner product and write juxtaposition
for exterior product. Use the following word in lexicographic order on
increasing triples, taking each coefficient to be one minus the digit.
\begin{center}
\texttt{00000000000000010000000000000010000001112110002110000000}
\end{center}
Write $D$ for the sum of $p_i p_j p_k$ with these coefficients, and
$S=\sum w_i$. The comass $\|D\|_*$ is the maximum absolute value on
orthonormal triples. Let $\mu>0$ be determined by
$\sum_i\arctan(w_i/\mu)=\pi$, and put $\lambda=\mu^2$.
The comparison quantity $S\lambda$ is the squared comass for all
coefficients equal to one, by the arc formula used in \cite{Disk}.

\begin{theorem}\label{main}
For all positive weights, $\|D\|_*^2\le S\lambda$. The inequality is
strict if $w_0+w_1\ge w_5+w_6+w_7$.
\end{theorem}

Here is why the strict assertion suffices. Overall sign is immaterial,
so the boundary reduction of \cite{Disk} applies to this word in its
open list. If the quotient exceeds one anywhere, it has an interior
maximum above one after normalizing $S=1$. Off the pair $2,3$ their
alternating links agree, and the only indices contributing to triples
containing the pair are $0,1,4$. By the paired variation bound of
\cite{Seven}, the omitted mass is strictly smaller than the contributing
mass after removing any one contributor. The fixed-word justification
is given in the paired links argument of \cite{Disk}. Removing index 4
gives the asserted mass condition, a contradiction.

\section{Using the other pair}
Put $a=w_0+w_1$, $y_i=w_{i+2}$ for $0\le i<6$, $m=\sum y_i$,
$r=y_3+y_4+y_5$ and $R=\sum_{j=2}^7p_j$. Set $d=R/\sqrt m$ and
$U=p_0+p_1$. Inspection gives
\[
 D=p_0p_1R+UK+T,\qquad K=\sum_{2\le i<j\le7}p_ip_j-p_4p_5,
\]
where $T$ is the restriction of $D$ to the last six axes. Put
$K=dP+J$ with $P=\iota_dK$, so $\iota_dJ=0$.
For a vector $v$ on those axes perpendicular to $d$, use
\[
 N=|v|^2,\quad V=|\iota_vK|^2,\quad M=|\iota_vT|^2,\quad u=K(v,R).
\]
Single bars denote Euclidean norm, using the coefficient norm for forms.
Let $s_j$ be elementary symmetric functions of $y$ and set
\[
 H=m\lambda^2-s_3\lambda+s_5,\qquad
 Z=\lambda^3-s_2\lambda^2+s_4\lambda-s_6,\qquad Q=\lambda H-mZ .
\]
If $x=\sum_i\arctan(y_i/\mu)$ then
$\prod_i(\mu+\mathrm i y_i)=Z+\mathrm i\mu H$.
As $x<\pi$, $H>0$. In addition
\[
 g=Q/H=\lambda-m\mu\cot x>0
\]
since for $x<\pi/2$ repeated tangent addition gives $\tan x>m/\mu$.
For $x\ge\pi/2$ the sign is immediate.

\begin{lemma}\label{mat}
For every $\lambda$ above the larger zero of $H$, the forms
\[
 A=\lambda N-V-Zu^2/Q,\qquad B=m\lambda N-M-\lambda H u^2/Q
\]
satisfy $A>0$ and $B+rA>0$ on nonzero $v$ perpendicular to $d$.
\end{lemma}

\begin{proof}[Proof of the strict assertion given Lemma~\ref{mat}]
The larger zero corresponds to $x=\pi$ since the angle decreases
strictly from $3\pi$ to zero with increasing $\mu$ and crosses $2\pi$
first. We are therefore in the interval of the lemma.

Use the contraction argument of \cite{Binary} with external axes
spanning $p_0,p_1,d$. Choose an orthonormal basis $b_1,b_2,b_3$ there
with $U,d$ in the first two directions. Every test three-plane contains
a unit vector $z b_3+v$ perpendicular to $b_1,b_2$. Contract
$D/\sqrt{S\lambda}$ with this vector. Its component with two external
axes has squared norm $(fz+\alpha P(v))^2$ with appropriate signs and
\[
 f^2=\frac{w_0w_1m}{S\lambda},\qquad \alpha^2=\frac a{S\lambda}.
\]
The terms from $UJ$ and $T$ are orthogonal to this component and
to each other because only the former contains a prefix axis.
Since $\mu\cot x=(w_0w_1-\lambda)/a$, we have $f^2+g\alpha^2=1$.
Cauchy's inequality bounds the squared norm of the contraction by
\[
 z^2+\frac{u^2}{mg}
 +\frac{a(V-u^2/m)+M}{S\lambda}
 =1-\frac{(a-r)A+(B+rA)}{S\lambda}.
\]
For $a\ge r$ this is strictly below one when $v\ne0$.
When $v=0$ the exact square is $f^2<1$. Evaluation on the other
two orthonormal vectors is bounded by the contraction norm.
Compactness gives the strict assertion.
\end{proof}

\section{Two polynomial tests}
\begin{proof}[Proof of Lemma~\ref{mat}]
Use coordinates $\xi_i=\sqrt{y_i}v_{i+2}$ so $\sum\xi_i=0$.
Choose $(c,b)=(1,0)$ or $(r,1)$. Write $L$ for the matrix of
$(c+bm)\lambda N-cV-bM$ in the six coordinates before restriction,
and $\ell$ for the column of the linear functional $u$. Set
$C=cZ+b\lambda H$, $D_y=\operatorname{diag}(y_i)$ and let $\mathbf1$
be the all-ones column. Form
\[
 F=-\det\begin{pmatrix}
 D_yL&D_y\mathbf1&D_y\ell\\
 \mathbf1^t&0&0\\
 C\ell^t&0&Q
 \end{pmatrix}.
\]
The diagonal factors cancel the denominators in $N$. Taking the
Schur complement of $Q$ and changing basis to $e_i-e_5$ for $i<5$
followed by $e_5$ shows that $F$ is $Q\prod y_i$ times the determinant
of $cA+bB$ on the first five basis vectors in these coordinates.
In particular $F$ has degree at most seven in $\lambda$, since $Q$
has degree two and the rank-one term occurs at most once.

We show $F>0$ on the specified interval with strictly positive leading
coefficient. This suffices. Indeed on the kernel of $u$ the restricted
form is positive definite for large $\lambda$, so at most one eigenvalue
can be nonpositive there on the full hyperplane. Positive determinant
then gives positive definiteness, which persists since $Q$ and $F$
do not vanish.

Let $Y$ be $m$ times the larger zero of $H$. Newton's inequalities
on six positive variables give
$(s_3/20)^2\ge (m/6)(s_5/6)$ by log concavity. Thus
\[
 Y^2=s_3Y-ms_5,\qquad 9s_3/10\le Y\le s_3 .
\]
Expand $m^7 F((Y+t)/m)$ and reduce powers of $Y$ by this identity.
Write the coefficient of $t^j$ as $b_j+a_jY$. Keeping only positive
monomials in $a_j$ gives $a_j^+$. Since $s_3-Y=ms_5/Y$,
\[
 9s_3(b_j+a_jY)\ge z_j
 :=9s_3(b_j+s_3a_j)-10ms_5a_j^+ .
\]
Here is the exact expansion check. The columns count nonzero monomials
after collecting in the six variables.
\begin{center}
\begin{tabular}{rrr}
\toprule
$j$ & $A$ & $B+rA$\\
\midrule
7&118&2534\\
6&893&12746\\
5&3004&27535\\
4&7461&52187\\
3&15842&90938\\
2&30183&148705\\
1&53092&231161\\
0&64654&332389\\
\bottomrule
\end{tabular}
\end{center}
Every coefficient is positive except for 49 terms in the second
test at $j=6$. Let $n$ be their sum with signs retained.
The polynomial $4z_7z_5-n^2$ has 208373 terms, all positive.
Hence $z_7t^2+nt+z_5>0$ by completing the square. Multiplying by
$t^5$ and restoring the other terms proves the claim for $t>0$.

The arithmetic is implemented
in \texttt{certificate.py}. For both forms remove the square-root
weight factors and contract the resulting alternating array with
each coordinate vector. For the $(i,j)$ entry of the Gram matrix
sum the products of the two links on every common index set, weighted
by the product of the $y$'s in that set. These give $V,M$ since the
contracted index is already weighted in $\xi$. For $\ell$ sum the
first link against the weights. Expand the displayed determinant by
successive rows. If $F=\sum F_i\lambda^i$, start $(b,a)=(0,0)$ for
each $j$ and for $i=7,\ldots,j$ update simultaneously by
\[
 (b,a)\gets\left(\binom ij m^{7-i}F_i-ms_5a,\ b+s_3a\right).
\]
This is multiplication by $Y$ followed by addition of the next
coefficient. The final pair gives $b_j,a_j$ above.

A second calculation in \texttt{replay.py} first eliminates $\xi_5$.
The extra term from $\xi_5^2/y_5$ is rank one. After scaling rows
by their respective weights and multiplying the determinant by $y_5$,
only the unchanged determinant and five single column replacements
are needed. The script checks both polynomials and all sixteen lower
bounds against the first calculation using explicit powers of $Y$.
\end{proof}

\section{Scope}
Starting with the ten direct words of \cite{Simple}, remove the word
of Theorem~\ref{main} and iterate the averaging rules of \cite{Disk}
until stable. Recounting unordered pairs of triangulations without
a common diagonal gives $23357$ of $23391$ pairs covered. The remaining
$34$ involve nine direct words and eight averages. This leaves the
general eight-step problem open. The Lean file
\texttt{Item20SixSuffix.lean} covers scalar inequalities in the argument.
The contraction, polynomial computations and disk enumeration are
outside that formalization.

\end{document}